\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={Growth alone does not bound complementary-sequence iteration},
pdfauthor={Daniel Cahill}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\color{ink}\bfseries Growth alone does not bound\\ complementary-sequence iteration:\\ a counterexample and a sharp gap condition}
\author{Daniel Cahill\\Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We disprove Conjecture 2 of Chai Wah Wu, \emph{Algorithms for
complementary sequences}, INTEGERS 25 (2025), A95, in its
stated asymptotic-growth form. A single strictly increasing
sequence $f(m)\sim m^3$ causes the complementary-sequence
iteration to require exactly $2t+2$ updates at the inputs
$n=t^6-t^2+1$, for every integer $t\ge2$.
Consequently the proposed bound $k+1$ fails infinitely often
for every positive integer $k$ despite growth faster than
$m^{1+1/k}$. We also prove a corrected sufficient condition:
if every consecutive gap satisfies
$(f(m+1)-f(m))^k\ge m$, then at most $k+1$ updates suffice
at every input. This bound is sharp for every $k$.
The unrestricted original counterexample, real growth limits,
local-gap theorem and sharp family are verified in Lean 4.
\end{abstract}

\section{The original iteration and question}

Let $f$ be any strictly increasing sequence of positive
integers with infinite complement. Use $f(0)=0$ solely as
an indexing convenience. For $x\ge0$, let
\[
 C(x)=\#\{m\ge1:f(m)\le x\},\qquad H(x)=x-C(x).
\]
Thus $C$ counts the excluded values of $f$ and $H$ counts
the complementary positive integers. Write $p(n)$ for the
$n$th positive integer not in the range of $f$.
The iteration considered by Wu~\cite[Section 2.1, Algorithm~1]{wu}
starts at $x_0=n$ and performs updates
\[
       x_{i+1}=g_n(x_i),\qquad g_n(x)=n+C(x).
       \tag{1}
\]
It stops when it attains the smallest fixed point, $p(n)$.
By an update we mean one application of $g_n$, not a
subsequent evaluation used to recognize equality.

On printed page 18, Conjecture 2 of~\cite{wu} proposes that,
for $k\ge1$, growth of the excluded sequence faster than
$m^{1+1/k}$ suffices to bound the number of updates by $k+1$.
We interpret this in its usual asymptotic sense,
$f(m)/m^{1+1/k}\to+\infty$, for positive integer $k$.
In contrast, the earlier Theorem 1 of~\cite{wu}, credited
there to Lambek and Moser~\cite{lm}, explicitly requires
$f(m+1)-f(m)\ge m$ at every positive $m$, and obtains
the two-update bound. The distinction between an
asymptotic growth condition and a pointwise gap condition
is essential.

\begin{lemma}[Exact rank and errors]\label{lem:rank}
For $q\ge0$, $C(x)=q$ if and only if
$f(q)\le x<f(q+1)$. The value $p=p(n)$ is the least $x$
satisfying $H(x)=n$, and $p=n+C(p)$.
The sequence in (1) is nondecreasing and bounded above by
$p$. With $e_i=p-x_i$, one has
\[
 e_{i+1}=C(p)-C(x_i)
    =\#\{m\ge1:x_i<f(m)<p\}.
 \tag{2}
\]
\end{lemma}

\begin{proof}
Since $f(m)\ge m$, the count is finite. Strict increase
gives the claimed rank interval, including $q=0$.
The function $H$ starts at zero and increases by exactly
one at a complementary integer and by zero otherwise.
This proves the least-rank statement and shows that $p$
itself is not an excluded value. A fixed point of $g_n$
has $H(x)=n$. Since $n\le p$ and $g_n$ is nondecreasing,
induction bounds all iterates by $p$; the initial step
is nondecreasing, hence all subsequent steps are. Their
integer values eventually stabilize at a fixed point,
necessarily $p$. Subtracting (1) from $p=n+C(p)$ gives
(2).
\end{proof}

\section{A single sequence with unbounded update counts}

\begin{theorem}[Counterexample to Conjecture 2]\label{thm:counter}
For $m\ge1$ put
\[
 f(m)=t^6+m-t^2,\qquad t=\lfloor\sqrt m\rfloor.
 \tag{3}
\]
This is a strictly increasing positive integer sequence
with infinite complement, and $f(m)\sim m^3$.
For every integer $t\ge2$ the input
$n_t=t^6-t^2+1$ satisfies
\[
  p(n_t)=t^6+2t+1,\qquad
  \min\{i\ge0:x_i=p(n_t)\}=2t+2.
 \tag{4}
\]
In particular, for every positive integer $k$, the proposed
bound fails at arbitrarily large $n$, even though
$f(m)/m^{1+1/k}\to+\infty$.
\end{theorem}

\begin{proof}
The indices $t^2,\ldots,(t+1)^2-1$ form a block of
length $L=2t+1$, whose excluded values in (3) are
\[
       t^6,\ t^6+1,\ \ldots,\ t^6+2t .
 \tag{5}
\]
The following block begins at $(t+1)^6>t^6+2t+1$
for $t\ge1$. Thus the sequence increases strictly,
and the gaps between blocks give an infinite complement.

For $t^2\le m<(t+1)^2$, one has $0\le m-t^2\le2t$.
The identity
\[
 m^3-t^6=(m-t^2)(m^2+mt^2+t^4)
\]
first shows that $f(m)\le m^3$; it also gives
\[
 0\le m^3-f(m)\le 6tm^2,\qquad
        t\bigl(m^3-f(m)\bigr)\le6m^3.
 \tag{6}
\]
Since $t\to\infty$, (6) proves $f(m)/m^3\to1$.
For every $k\ge1$, the exponent $1+1/k\le2$;
thus $f(m)/m^{1+1/k}\to+\infty$.

Now fix $t\ge2$, set $M=t^2$, $A=M^3$ and
$n=A-M+1$. The preceding excluded value is at most
$(M-1)^3<n<A=f(M)$. Lemma~\ref{lem:rank} gives
$C(n)=M-1$ and hence $x_1=A$. Along the block (5)
we have exactly
\[
       C(A+j)=M+j,\qquad 0\le j<L .
\]
Consequently $x_{j+1}=A+j$ and
$x_{j+2}=A+j+1$ for $0\le j<L$, by induction.
The first integer after this block is $A+L$, strictly
before the next excluded value. Both $A+L-1$ and $A+L$
have excluded count $M+L-1$. Their complementary
counts are therefore $n-1$ and $n$, respectively.
By Lemma~\ref{lem:rank}, $p(n)=A+L$ is the least fixed point.
It is first reached at update $L+1=2t+2$, proving (4).
The inputs $n_t=t^6-t^2+1$ and update counts are unbounded,
so for every fixed $k$ the violation occurs infinitely often.
\end{proof}

\begin{center}
\begin{tabular}{rrrr}
\toprule
Block index $t$ & Input $n_t$ & Complement $p(n_t)$ & Updates\\
\midrule
2 & 61 & 69 & 6\\
3 & 721 & 736 & 8\\
4 & 4081 & 4105 & 10\\
5 & 15601 & 15636 & 12\\
\bottomrule
\end{tabular}
\end{center}

This is an asymptotically cubic counterexample, not a
construction with only finitely many anomalous terms.
The source's quadratic-gap theorem remains intact:
inside (5) the consecutive gaps are only one.

\section{A sufficient local condition}

\begin{theorem}[Corrected iteration bound]\label{thm:local}
Let $k\ge1$ be an integer and $f$ a strictly increasing
positive integer sequence. Suppose that for every $m\ge1$,
\[
        \bigl(f(m+1)-f(m)\bigr)^k\ge m .
        \tag{7}
\]
Then the complement is infinite, and for every $n\ge1$,
the iteration (1) satisfies $x_{k+1}=p(n)$.
\end{theorem}

\begin{proof}
All gaps after index $m\ge2$ are at least two by (7),
so the complement is infinite. Fix $n$. Define
$a=C(n)$. If $a=0$, then $n$ itself is the required
least fixed point and we are done.

Otherwise, choose the least positive integer $D$ such
that $D^k>a$. It exists, $D\ge2$, and each gap between
consecutive excluded values above $n$ is at least $D$:
the earlier index in such a pair is at least $a+1$, so
its gap raised to the $k$th power exceeds $a$ by (7).
For $j\ge0$ put
\[
       T_j=\sum_{\ell=0}^{j-1}D^\ell,\quad T_0=0,
       \qquad T_{j+1}=D T_j+1 .
\]
In particular,
\[
       (D-1)T_j=D^j-1.
       \tag{8}
\]
Let $p=p(n)$ and $e_i=p-x_i$ as in
Lemma~\ref{lem:rank}. The first error is
$r=e_1=C(p)-a$: it counts the excluded values in
$(n,p)$, since $p$ is not excluded.
If $r>0$, the first and last of these values are
separated by at least $(r-1)D$ and lie in
$[n+1,p-1]$. Thus
\[
    (r-1)D+2\le p-n=a+r,
    \qquad (D-1)r\le a+D-2.
\]
Using $a<D^k$ and (8) yields
\[
 (D-1)r < D^k+D-2=(D-1)(T_k+1).
\]
As $r$ is integral, $e_1=r\le T_k$. This also holds if
$r=0$.

For a subsequent update, let $s=e_{i+1}>0$. By (2)
it counts the $s$ excluded values in $(x_i,p)$, whose
successive gaps are at least $D$, since $x_i\ge n$.
Their first and last values lie in $[x_i+1,p-1]$, giving
\[
                 (s-1)D+2\le e_i.
                 \tag{9}
\]
If $e_i\le T_j=D T_{j-1}+1$ with $j\ge1$, the
assumption $s\ge T_{j-1}+1$ contradicts (9).
Thus $e_{i+1}\le T_{j-1}$, including the case $s=0$.
Starting from $e_1\le T_k$ and applying this implication
$k$ times gives $e_{k+1}\le T_0=0$, as required.
\end{proof}

For $k=1$, condition (7) is the local-gap hypothesis
of Wu's Theorem 1, attributed to Lambek and Moser.
For general $k$, condition (7) is the natural pointwise
replacement $f(m+1)-f(m)\ge m^{1/k}$.
Theorem~\ref{thm:local} is not a claim that the original
growth-only assertion is true.

\section{Sharpness of the corrected bound}

\begin{theorem}[Exact sharp family]\label{thm:sharp}
For every positive integer $k$, some sequence
satisfying (7) needs exactly $k+1$ updates at a
positive input.
\end{theorem}

\begin{proof}
Fix $k\ge1$, set $Q=3^k$ and define
\[
             f(j)=3j+\bigl(\max(j-Q,0)\bigr)^2 .
             \tag{10}
\]
This is strictly increasing with gaps equal to three
before $Q$. For $j<Q$, the $k$th power of the gap
is $3^k=Q>j$. For $j\ge Q$ write $u=j-Q$.
The gap is $4+2u$, and
\[
       (4+2u)^k\ge(3+u)^k\ge3^k+u=j ,
\]
where the second inequality follows by expanding the
integer power (or by induction on $k\ge1$).
Hence (7) holds everywhere.

Put $D=3$ in the definition of $T_j$ and set
\[
  a=3^{k-1},\qquad r=T_{k-1}+1=\frac{a+1}{2},
  \qquad M=a+r,\qquad n=3a+2.
\]
Since $r\le a$ and $a\ge1$, $M+1\le3a=Q$.
Thus the excluded values through index $M+1$ are
exactly $3j$. It follows that $C(n)=a$. Set
$p=3M+1=n+M$, using $2r=a+1$. Since both $p-1$ and
$p$ have excluded count $M$, their complementary
counts are $n-1$ and $n$, so $p=p(n)$.

The first error is $e_1=r=T_{k-1}+1$. The excluded
values between $n$ and $p$ are precisely
$p-1-3h$ for $h=0,\ldots,r-1$.
For every subsequent error with $2\le e_i\le r$,
counting those values in $(x_i,p)$ gives
\[
                  e_{i+1}=1+\left\lfloor
                     \frac{e_i-2}{3}\right\rfloor .
 \tag{11}
\]
If $e_i=1$, the interval contains none and $e_{i+1}=0$.
Since $T_j=3T_{j-1}+1$, (11) reduces an error
$T_j+1$ with $j\ge1$ exactly to $T_{j-1}+1$.
Therefore
\[
             e_i=T_{k-i}+1>0\quad(1\le i\le k),
             \qquad e_{k+1}=0 .
\]
Also $x_0=n<p$, so the first attainment is exactly
at update $k+1$.
\end{proof}

\section{Formal verification and reproduction}

The accompanying project uses Lean 4.19.0 and Mathlib
revision\par\noindent\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.\par\noindent
The core representation counts positive indices $j+1$
in a finite range and proves they count exactly the
positive excluded values. It separately counts the
complementary values by their literal predicate. The
least-rank bridge proves that the positive $p$ with
complementary count $n$ and absent from the excluded
sequence is the least fixed point. Thus the original
one-based indexing and update algorithm are retained.

The main declarations are:
\begin{description}
\item[\texttt{Wu.original\_false}] the exact universal original
assertion is false, with its real-power growth hypothesis
interpreted as a limit to infinity;
\item[\texttt{Wu.no\_eventual\_bound}] one strictly increasing
sequence has infinite complement, the real cubic limit,
the real-power growth condition for every positive
integer $k$, and counterexamples beyond every input
threshold;
\item[\texttt{Wu.block\_exact}] all block indices $t\ge2$,
their complementary ranks, exact update values and
strictly smaller preceding iterates;
\item[\texttt{Wu.local\_bound}] the unrestricted corrected
gap theorem for every positive integer $k$, every
sequence satisfying (7), and every complementary rank;
\item[\texttt{Wu.sharp\_exact}] the actual family (10),
all its gap hypotheses, exact rank and earliest update.
\end{description}

The independent literal import audit expands the original
growth, counting and complement predicates, including the
real exponent in the statement, and checks the exact
all-index counterexample, the sharp family and the
corrected hypotheses. A fresh source-only replay with
trust level zero verifies each module and the final
audit; all reported axioms are standard
\texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. No finite experiment is used as
a proof of the universal claims. The optional exact-integer
diagnostic checks 49 square-block probes, 30 sharp examples
and 16,000 additional local-gap inputs.

\paragraph{Scope and disclosure.}
The paper refutes the growth-only Conjecture 2 and proves
a corrected sharp pointwise statement. It does not claim
priority for the Lambek--Moser method or Wu's two-update
theorem. The author directed the research; AI assistance
was used extensively in mathematical derivation, formal
verification and manuscript preparation. The mathematical
claims rest on the stated proofs and accompanying
kernel-checked source. The manuscript is prepared for
review, not presented as externally peer-reviewed.

\end{document}